\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}

\title{Ranking on Bipartite Graphs with Online Degree at Most $3$:\\A Competitive Ratio of at Least $0.6513$}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In online bipartite matching, the algorithm Ranking gives every offline vertex an independent uniform rank and matches each arriving online vertex to its free neighbour of smallest rank. We show that when every online vertex has at most $3$ neighbours, the competitive ratio of Ranking is at least $2251188449/3456000000=0.651385\ldots$, above $1-1/e=0.632121$. The proof uses the randomized primal-dual framework with a nondecreasing gain-sharing function; a case analysis over two further free neighbours of an online vertex reduces the ratio to a minimum of an explicit function over three parameters, which is evaluated in exact rational arithmetic for a $40$-step gain function.
\end{abstract}

\section{Result}

\paragraph{Previous best bounds.} For online degree at most $d$, the best guarantee of the randomized primal-dual framework with a nondecreasing gain-sharing function is analysed in \cite{C26}: it is exact for $d=1$ and $d=2$ ($0.7149$ for the framework, $0.7177$ for Ranking at $d=2$) and approaches $1-1/e$ as $d$ grows, with rates but without a numerical value at $d=3$. The bound here is a concrete value at $d=3$ in the same framework. For the integral optimum $I(3)$ the known upper bound is $0.684132$ \cite{F26}; the exact value is not determined.

\begin{theorem}\label{thm:main}
If every online vertex has at most $3$ neighbours, the competitive ratio of Ranking is at least $2251188449/3456000000=0.651385\ldots$.
\end{theorem}

\paragraph{Scope.} Same framework as \cite{C26}; the gain function below is a $40$-step function and a finer function gains at most about $2\cdot10^{-4}$. Nothing is claimed for the upper bound.

\section{Ranking and the dual argument}

Each offline vertex gets an independent uniform rank in $[0,1]$. Online vertices arrive one by one with at most $3$ neighbours each; an arriving vertex is matched to its free neighbour of smallest rank, if there is one. Fix a nondecreasing $g:[0,1]\to[0,1]$ with $g(1)=1$, $G(t)=\int_0^tg$ and $H=G(1)$. When an offline vertex of rank $r$ is matched to an online vertex, give the offline vertex the share $\alpha=g(r)$ and the online vertex $\beta=1-g(r)$; all other shares are $0$. The shares sum to the size of the matching. So if $\E[\alpha_u+\beta_v]\ge c$ for every edge $(u,v)$ of a maximum matching, the expected matching has size at least $c$ times the maximum.

\section{Step 1: the gain of one edge}

Fix an edge $(u,v)$ of a maximum matching, $u$ offline and $v$ online. Fix the ranks of all offline vertices except $u$ and run Ranking without $u$. Let $t$ be the largest match rank ($1$ if unmatched) among the online neighbours of $u$ that arrive before $v$ ($t=0$ if there are none) and $y$ the match rank of $v$ ($1$ if unmatched, with $1-g(1)=0$). Adding an offline vertex never raises the match rank of any online vertex. Now insert $u$ with rank $r$:
\begin{itemize}
\item $r<t$: $u$ is matched before $v$, so $\alpha_u=g(r)$, and $\beta_v\ge1-g(y)$;
\item $t<r<y$: $u$ is free when $v$ arrives and has the best rank, so $v$ takes $u$ and $\alpha_u+\beta_v=1$;
\item $r>\max(t,y)$: $v$ is matched as without $u$, so $\alpha_u+\beta_v\ge1-g(y)$.
\end{itemize}
Integrating over $r$ gives $\E[\alpha_u+\beta_v\mid\text{other ranks}]\ge h(t,y)$ with
\[
h(t,y)=G(t)+(y-t)^++(1-g(y))\bigl(1-(y-t)^+\bigr),\qquad h(t,1)=G(t)+1-t\ge H\ \text{ because }g\le1 .
\]

\section{Step 2: a second free neighbour of $v$}

Let $w_1,w_2$ be the other neighbours of $v$ (a vertex of lower degree has fewer). Run Ranking without $u,w_1,w_2$; this gives thresholds $a_1,a_2$ (the rank below which $w_1,w_2$ are matched before $v$ arrives) and $T$ (the value of $t$). If $w_1$ is added with rank $r_1<a_1$, it is matched earlier by another online vertex; then the thresholds of $w_2$ and $u$ become $s_2(r_1)\le a_2$ and $t_2(r_1)$ (adding an offline vertex never raises a match rank), and symmetrically $s_1(r_2)\le a_1$, $t_1(r_2)$. The ranks $r_1,r_2$ are independent of the run without $u,w_1,w_2$, so conditioning on them is legitimate. The cases for the pair $(t,y)$ are disjoint and exhaustive:
\begin{itemize}
\item $r_1>a_1$ and $r_2>a_2$: both are free when $v$ arrives, $(t,y)=(T,\min(r_1,r_2))$;
\item $r_1<a_1$ and $r_2>s_2(r_1)$: only $w_2$ is free, $(t,y)=(t_2(r_1),r_2)$;
\item $r_2<a_2$ and $r_1>s_1(r_2)$: only $w_1$ is free, $(t,y)=(t_1(r_2),r_1)$;
\item otherwise neither is free, $y=1$ and the value is at least $H$ by Step 1.
\end{itemize}

\section{Step 3: the inequality}

Let $e(a)=\min\bigl(0,\ \min_{t,\ s\le a}\int_s^1(h(t,r)-H)\,dr\bigr)$. Integrating the cases and using $s_2\le a_2$, $s_1\le a_1$ gives
\[
\E[\alpha_u+\beta_v]\ \ge\ H+\iint_{\{r_1>a_1,\ r_2>a_2\}}\bigl(h(T,\min(r_1,r_2))-H\bigr)\,dr_1\,dr_2+a_1\,e(a_2)+a_2\,e(a_1).
\]
For degree $2$ the bound is at least $H+e(1)$ and for degree $1$ at least $H$. The minimum over $(a_1,a_2,T)\in[0,1]^3$ gives the ratio.

\section{The certificate}

The certificate fixes a $40$-step function $g$ (in thousandths: $457$ on the first eleven steps, then $515,526,539,552,564,577,589,602,615,631,646,657,688,705,720,734,751,770,787,805,822,839,859,879,899,920,941,996,1000$), so $H=5231/8000$. It evaluates the minimum in exact rational arithmetic on a grid of $120$ cells. Between grid points the expression is concave separately in $a_1$, in $a_2$ and in the cell variable of $e$, so the value at the upper node is a valid lower bound; in $t$ it is linear up to a convex kink, which costs at most $g\,w^2/4$ (one line) and $g\,w^2/2$ (two lines) for cell width $w$, and the script subtracts these penalties. The minimum is at the grid point $(t,a_1,a_2)=(84,83,83)/120$ and equals $2251188449/3456000000=0.6513855\ldots$; the run takes a few seconds. An independent floating-point minimization on a dense grid gives $0.65145$. For degree $2$ the bound is $H+e(1)=0.65266$ and for degree $1$ it is $H=0.653875$, both above the certified value. This proves Theorem~\ref{thm:main}.

\section{Checks}

An independent simulation of Ranking on $150000$ random instances with online degree $3$ tests the case structure of Step 2 and the gain bound of Step 1 pointwise, with no violations. On the hard instances of \cite{F26} (layered gadgets with $81$ and $243$ vertices) Ranking attains $0.684$, above the certified bound. The certificate script and the simulation are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/ranking-online-degree-three}.

The author chose the problems and is responsible for the content.

\end{document}